\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=164mm,top=23mm,bottom=23mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage{tikz}
\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.65em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)},pdftitle={Hausdorff dimensions of Cartesian powers},pdfsubject={Independent samples, mixed products and Fourier decay}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Q}{\mathbb Q}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\hypersetup{bookmarksdepth=2}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\di}{\dim_{\mathrm H}}
\newcommand{\mH}{m_{\star}}

\newcommand{\bhat}{\widehat{\Z}}
\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\Hz}{\mathsf H}

\newcommand{\e}{\mathrm e}

\newcommand{\ddim}{\underline{\dim}_{\mathrm H}}
\newcommand{\udim}{\overline{\dim}_{\mathrm H}}

\newcommand{\DD}{\mathcal D}

\newcommand{\XX}{\mathcal X}

\newcommand{\HH}{\mathcal H}

\DeclareMathOperator*{\esssup}{ess\,sup}
\DeclareMathOperator*{\essinf}{ess\,inf}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Hausdorff dimensions of Cartesian powers\par}
\medskip
{\large Independent samples, mixed products and Fourier decay\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
We characterize the sequences of Hausdorff dimensions of the Cartesian
powers of a compact subset of the line. The only restrictions are
superadditivity and an increase of at most one per step, starting
from zero. If one probability is to realize the dimensions on every
set of positive product measure, the dimension per copy must also
be nondecreasing.

More generally, we give finite linear tests for the simultaneous
prescription of three dimensions on all mixed products of a countable
family. These are the lower and upper Hausdorff dimensions of the
product probability and the Hausdorff dimension of its support.
The distinction matters already in the third power. A positive
probability of finding a pair with high dimension forces the same
estimate on two pairs sharing one entry. At order seven even testing
every way of copying one such event can give a strictly wrong answer.
We prove a sharp inequality by combining two events.

The realizations have full information dimension and full intermediate
dimensions at every positive parameter. We can attain the Fourier
decay exponents given by the one-dimensional Hausdorff bounds.
In a second version we impose prescribed empirical limit sets for
analytic observations and show that deviations at comparable times
can be kept apart for every finite tuple of distinct support points.
For simultaneous orbit laws the same construction realizes different
families of limits almost surely and on a residual set.
\end{abstract}

\tableofcontents
\clearpage
\section{How large can a power be?}\label{sec:intro}

For a nonempty compact set $K\subset(0,1)$ put $h_0=0$ and
$h_r=\di K^r$ for $r\ge1$. Here $K^r$ is a Cartesian power,
with the maximum metric. A probability $\mu$ of support $K$ gives
two further sequences. For any Borel probability $\nu$ on a cube put
\[
 \ddim\nu=\inf_{\nu(A)>0}\di A,\qquad
 \udim\nu=\inf_{\nu(A)=1}\di A,
\]
where $A$ ranges over Borel sets. Write
\[
       l_r=\ddim \mu^{\otimes r},\qquad
       u_r=\udim \mu^{\otimes r}.
\]
Always $l_r\le u_r\le h_r$. Thus $l_r=h_r$ means that every Borel
subset of $K^r$ of positive product probability has dimension $h_r$.

\begin{theorem}[Powers of one set]\label{th:one}
A sequence $(h_r)_{r\ge0}$ occurs if and only if
\begin{equation}\label{eq:elementary}
 h_0=0,\qquad 0\le h_1\le1,\qquad
 h_{p+q}\ge h_p+h_q,\qquad h_{r+1}\le h_r+1 .
\end{equation}
One can simultaneously have $l_r=u_r=h_r$ at every order
if and only if, in addition,
\begin{equation}\label{eq:per}
                       h_r/r\text{ is nondecreasing for } r\ge1 .
\end{equation}
In either realization one may require
\[
  \lim_{j\to\infty} \frac{\Hz(\DD_j\mu)}j=1,\qquad
  \widehat\mu(\xi)=o\big(|\xi|^{-h_1/2}\big)
        \quad (|\xi|\to\infty).
\]
For $h_1=0$ one may replace the last bound by any prescribed
subpower envelope as in Section~\ref{sec:profile}.
\end{theorem}

Here $\DD_j$ is the half-open dyadic grid of side $2^{-j}$, $\Hz$
is Shannon entropy in bits, and $\widehat\mu(\xi)=\int e(-\xi x)\dd\mu(x)$
with $e(t)=\exp(2\pi i t)$ and $\xi$ real. We use binary logarithms
unless indicated otherwise. The marginal decay assertion makes $K$
a Salem set. The first realization can always have $l_r=r h_1$ and
$u_r=h_r$. Both intermediate dimensions of $K^r$ are $r$ for every
positive parameter, even when all $h_r$ vanish.

\begin{example}\label{ex:powers}
For any $a\in[0,1]$ the smallest and largest sequences with
$h_1=a$ are $ra$ and $r-1+a$ for $r\ge1$. Both satisfy
\eqref{eq:per}. In contrast $h_r=\lfloor r/2\rfloor$ satisfies
\eqref{eq:elementary} but $h_2/2>h_3/3$. It is possible to
achieve the three dimensions $l_r=0$, $u_r=h_r=\lfloor r/2\rfloor$
on the same support.
\end{example}

The new restriction when $l_r$ and $u_r$ are prescribed separately
can be seen without a long sequence. We will prove that
\begin{equation}\label{eq:first}
                   u_3\ge u_2+\tfrac12 l_2.
\end{equation}
For example, $l_1=u_1=2/5$, $l_2=6/5$, $u_2=7/5$,
$l_3=9/5$, $u_3=19/10$ pass separate superadditivity,
the increment bounds and the monotonicity test on $l_r/r$.
They fail \eqref{eq:first}. For a second illustration we will see
in Section~\ref{sec:seven} why, with six earlier values of each sequence
fixed and $l_7$ given, a proposed $u_7$ of $5/2$ must be raised to
$21/8$. We give a complete test in the next section. The resulting conditions can be used through any finite
order without deciding on an extension first.

\paragraph{Two questions of Zindulka.}
One compact set answers both of the last two questions on
p.~35 of \cite{Z}. Take $0\le a<c<1$ and set $h_r=a+(r-1)c$ for
$r\ge1$. This sequence is superadditive, with increasing $h_r/r$.
Use the second realization in Theorem~\ref{th:one}. Writing
$p(E)=\lim_{r\to\infty}\di E^r/r$, we have
\[
  a=\di K < \inf_{K=\bigcup_i E_i}\sup_i p(E_i)
    =p(K)=c < \inf_{K=\bigcup_i E_i}\sup_i\underline{\dim}_{\rm B} E_i=1.
\]
The infima are over countable covers by subsets of $K$. The last
infimum is the lower packing dimension. Indeed, some piece $E$
has positive outer probability $z$. Every Borel superset of $E^r$
has product probability at least $z^r$, by induction on $r$ using
sections and Fubini. Thus $\di E^r=h_r$, since a set of smaller
dimension would have a Borel superset of smaller dimension by
intersecting countably many open covers of vanishing cost.
If $E$ meets $N_j$ dyadic cells of depth $j$, conditioning on
their union bounds the entropy by $1+z\log N_j+(1-z)j$.
Full information dimension now gives $\log N_j/j\to1$.

\subsection{Context and method}

The classical product inequalities bound the Hausdorff dimension
of a product from below by the sum of the Hausdorff dimensions and
from above by using the packing dimension of one factor.
Wei, Wen and Wen \cite[Theorems 1--3]{WWW} use synchronized digit
restrictions to realize ranges for two factors, separately for
several dimensions and under positivity hypotheses.
Haase \cite{Haase,HaaseP} gives
estimates for products of measures. Zindulka \cite{Z} studies the
limit of $h_r/r$ and its relation to covers at common depths.
For intermediate dimensions we use the definition in \cite{FFK}.
The distinction between the entropy of one measure at each depth and
the cost of covering a fixed number of copies is also central to the
constructions for sub-self-similar sets in \cite{Prefix}.
We impose no self-similarity. For the connection between lower
information dimension and the mean Hausdorff dimension of a full
shift, see \cite[Theorem A]{LPSS}.

A useful quantity is the loss from one bit per digit. For a tuple one
adds the losses at a \emph{common} depth and then takes a limit superior.
To keep the dimension of some product high, reserve a collection
of regions, one for each factor, in which the total loss can never
be too large. To give every tuple a short cover, assign it a depth
at which the loss is as large as possible under these constraints.
A region can occur many times in the tuple. This accounts for both
the simple answer for sets and the additional inequalities for
independent samples.

Section~\ref{sec:necessary} proves the necessities.
Section~\ref{sec:finite} gives the finite allocation argument and a
short digit proof for sets alone. Sections~\ref{sec:thin}--\ref{sec:fourier}
construct the simultaneous measures. The result about analytic
observations uses additional inputs from \cite{PN} only in the last
part of the paper. It can be omitted throughout the product problem.
\section{Three dimensions of mixed products}\label{sec:profile}

Fix a finite or countable set of colors. A type $\alpha$ is a finitely
supported vector of nonnegative integers on the colors. We use
$|\alpha|=\sum_i\alpha_i$ and the unit types $e_i$. Prescribe types
in a downward closed collection containing zero and the unit types.
All conditions are restricted to this collection. Put
\[
 K^\alpha=\prod_i K_i^{\alpha_i},\qquad
 \mu^\alpha=\bigotimes_i\mu_i^{\otimes\alpha_i},
 \quad K_i=\supp\mu_i\subset(0,1).
\]
The three desired values $l(\alpha),u(\alpha),h(\alpha)$ are
$\ddim\mu^\alpha,\udim\mu^\alpha,\di K^\alpha$, respectively.
Write the corresponding losses as
\begin{equation}\label{eq:deficits}
 L(\alpha)=|\alpha|-l(\alpha),\quad
 U(\alpha)=|\alpha|-u(\alpha),\quad
 D(\alpha)=|\alpha|-h(\alpha).
\end{equation}
Thus the largest loss is $L$. If $S$ is a finite set of positions
with a color at each position, write $[S]$ for its type. For convenience
we write $L(S)$ for $L([S])$, and similarly for the other functions.

\subsection{The tests}

Require all three functions to be nondecreasing in the componentwise
order and subadditive, with
\begin{equation}\label{eq:base}
                0\le D(\alpha)\le U(\alpha)\le L(\alpha)\le|\alpha|.
\end{equation}
For a set $S$ of prescribed type define the polytope
\[
 \XX(S)=\left\{x\in[0,1]^S:
               x(T):=\sum_{j\in T}x_j\le L(T)\quad(T\subset S)\right\}.
\]
Throughout, subset notation allows equality. The first test is
\begin{equation*}\tag{L}\label{eq:L}
                  \max_{x\in\XX(S)}x(S)=L(S).
\end{equation*}

For the second test partition $S$ into groups $G$. Within each group
partition the positions into nonempty classes $C$, each of one color.
Several classes can have the same color. Let $\widehat G$ contain one
representative of each class in $G$. For this choice of partitions
require
\begin{equation*}\tag{U}\label{eq:U}
 \max\left\{x(S):x\in\XX(S),\
   \sum_{C\text{ in }G}\max_{j\in C} x_j\le U(\widehat G)
                         \text{ for every }G\right\}\ge U(S).
\end{equation*}
Test every pair of partitions. Equivalently impose $x(T)\le U(\widehat G)$
for every transversal $T$ selecting one position from each class in $G$.
These are finite linear feasibility tests at each type.
The empty type needs no test.

\begin{theorem}[Mixed products]\label{th:main}
The monotonicity and subadditivity conditions, \eqref{eq:base},
\eqref{eq:L} and \eqref{eq:U} are necessary and sufficient. The
realization may use disjoint compact supports in any given open
subinterval of $(0,1)$ and has the following additional properties.
\begin{enumerate}
\item Every $\mu_i$ has information dimension one. All finite mixed
products have full packing dimension and full lower and upper
intermediate dimensions at each positive parameter.
\item For every type with $D(\alpha)>0$ prescribe a gauge $g_\alpha$
of exponent $h(\alpha)$. One can have
$\HH^{g_\alpha}(K^\alpha)=\infty$ simultaneously.
\item For every color $i$ the probability $\mu_i$ has Fourier decay
$o(|\xi|^{-l(e_i)/2})$. The analogous bounds at $u(e_i)$ and $h(e_i)$ can be attained
by a probability absolutely continuous with respect to $\mu_i$
and a probability carried by $K_i$, respectively.
When an exponent is zero, one can demand decay $o(\Psi_i(|\xi|))$
for an arbitrary prescribed subpower envelope.
\end{enumerate}
\end{theorem}

An envelope is a positive nonincreasing function on $[1,\infty)$
tending to zero. Subpower means
\begin{equation*}\tag{S}\label{eq:S}
                 \log(1/\Psi_i(t))=o(\log t).
\end{equation*}
At small frequencies use its value at one. A gauge is positive and
nondecreasing near zero, tends to zero there and has exponent $a$ if
$\log g(t)/\log t\to a$. For $h(\alpha)>0$ one may in particular
take $g_\alpha(t)=t^{h(\alpha)}$. For ordinary Hausdorff measure in
dimension zero it suffices that the set be infinite.

The powers in (iii) are optimal as exponents in $[0,1]$. Indeed
$O(|\xi|^{-t/2})$ gives finite $v$-energy for $0<v<t\le1$.
For example integrate a Gaussian of width $r$ against the difference
of two independent samples and use Fourier inversion to bound
the probability of distance at most $r$ by $O(r^w)$ for any
$v<w<t$. Summation gives the energy claim. Restricting to sets of
positive mass preserves finiteness of energy and forces their dimension
to be at least $v$, by restricting further to bounded potential.
This gives the respective upper bounds by the definitions of $l,u,h$.

\begin{corollary}\label{cor:single}
For sets alone one needs just $0\le D(\alpha)\le|\alpha|$,
monotonicity and subadditivity of $D$. There is a realization with
$U=D$ and $L(\alpha)=\sum_i\alpha_i D(e_i)$. For $L=U=D$ the
only additional condition is \eqref{eq:L} for $D$.
\end{corollary}

For a single color, \eqref{eq:L} says that $L_r/r$ is nonincreasing.
Indeed average the subset inequalities of each size at a maximizer.
Conversely use the constant vector $L_r/r$. In particular the
corollary gives Theorem~\ref{th:one}.
\section{An application to prescribed orbit limits}\label{sec:observations}

Here is the arithmetic version of the construction. Its main
feature is an assertion about \emph{all distinct points}, including
tuples of product probability zero.

\subsection{The data in one color}

For each color separately take the data of \cite[Theorem 2.1]{PN}.
An observation is a pair $(b,f)$, where $b\ge2$ is an integer which
is not a proper integer power and $f$ is nonconstant real analytic
on an open interval containing $[0,1]$. Take a nonempty finite or
countable list. At the same base disallow $f=rg+c$ for two entries,
$r\in\Q\setminus\{0\}$ and $c\in\R$. There is no cross-color restriction.
Write $\T=\R/\Z$ and let $\bhat$ denote the profinite integers,
recording all time residues. Use the probability
\[
 P_{b,n}(y)=\frac1n\sum_{j=0}^{n-1}\delta_{(j,b^jy\bmod1)}
                          \quad\text{on }\bhat\times\T .
\]
For each observation prescribe a compact connected set $A_{b,f}$
of probabilities invariant under $(a,z)\mapsto(a+1,bz)$ and containing
product Haar probability $\mH$. An entry is active if its prescribed
set is not a singleton. Let $E$ consist of points $x\in(0,1)$ for
which the cluster set of $P_{b,n}(f(x))$ is $A_{b,f}$ at every entry.
Put
\begin{equation}\label{eq:s}
 s=\inf_{(b,f)}\inf_{\lambda\in A_{b,f}}
            \frac{h_b(\pi_*\lambda)}{\log b},
\end{equation}
where $\pi$ is projection onto the circle and $h_b$ is metric entropy
of multiplication by $b$ in bits. We use subscripts $i$ to distinguish
colors when needed.

Take a finite nonempty list of distinct points $x$ and for each
a nonempty finite selection of its observations. For an integer
$q\ge1$, consider all tuples of the empirical laws at lengths chosen
separately from $[n/q,qn]$. Call the following the separation condition:
the cluster set as $n\to\infty$ consists exactly of the tuples where
one entry ranges over its prescribed set and the others equal $\mH$.
In particular every such tuple occurs at equal lengths. For one point
this condition for all its finite tests and all $q$ defines $E_*$
of \cite{PN}. We always ask for all choices of the points and tests.
These are tuples of empirical laws. Their joint distribution at
individual times is a different question.

\begin{theorem}[Distinct points]\label{th:obs}
Impose the additional constraints $h(e_i)\le s_i$ on the data of
Theorem~\ref{th:main}. Retain (i) and (ii), and replace (iii) by
\[
           \widehat\mu_i(\xi)=o(\Psi_i(|\xi|))\qquad (|\xi|\to\infty)
\]
for any envelopes satisfying \eqref{eq:S}, assuming also
\begin{equation*}\tag{D}\label{eq:D}
                       \sum_{j\ge1}\Psi_i(2^{2^j})=\infty
\end{equation*}
in each color having an active affine observation. Then one can
require $K_i\subset E_{*,i}$ and the separation condition on the
whole union of supports.

The additional dimension constraints are necessary. In any color
with an affine observation, \eqref{eq:S} is necessary for separation,
and \eqref{eq:D} is necessary if an affine observation is active.
These necessities hold even for big-oh decay at integer frequencies.
\end{theorem}

\begin{corollary}[Largest powers]\label{cor:largest}
For a single list with $s<1$ there is a compact
$K=\supp\mu\subset E_*$ in any given open subinterval with
\[
       \di K^r=\di E_*^r=\di E^r=r-1+s
                        \qquad (r\ge1).
\]
One may retain separation and the stated real-frequency bound.
The same probability can have information dimension one and
$l_r=u_r=r-1+s$ for every $r$. Moreover every nonempty relatively
open subset of $K^r$ has infinite Hausdorff measure for any one
preassigned gauge of exponent $r-1+s$ per order.
\end{corollary}

Indeed take $D=U=L=1-s$ on nonempty types. Any vector in
$\XX(S)$ satisfies all the transversal bounds. The upper bound for
$E^r$ follows from $\di E=s$ by \cite[Theorem 2.1]{PN} and covering
the other $r-1$ coordinates by cubes at the covering scale of the
first. The local gauge assertion uses the positive-probability
version of the estimate in Section~\ref{sec:apply}. If no observation
is active, $s=1$ and $E_*$ has full Lebesgue measure. The corresponding
dimension statements still hold, with no infinite critical measure
claim.

\subsection{What happens at a common time?}

Select one observation $(b_j,f_j)$ at each of $r$ positions of
specified colors, allowing repetitions. On the product of supports
consider the empirical law of
\begin{equation}\label{eq:common}
            \big(t,b_1^t f_1(x_1),\ldots,b_r^t f_r(x_r)\big)
                 \quad(0\le t<n)
\end{equation}
on $\bhat\times\T^r$. Let $\mathcal J$ consist of all probabilities
invariant under simultaneous advance of the clock and the circle
maps whose phase-circle marginals all equal $\mH$, except that
one of them may be any member of its prescribed set. Write
$\mathcal J_0$ for the subfamily obtained by taking this one
phase-circle marginal and adjoining independent circle Haar
coordinates.

\begin{theorem}[Two notions of typicality]\label{th:typical}
In Theorem~\ref{th:obs} one can additionally achieve the following
simultaneously on all finite products, including types with no
dimension specified.
\begin{enumerate}
\item For product probability almost every tuple, the cluster set in
\eqref{eq:common} equals $\mathcal J_0$.
\item On a dense $G_\delta$ of tuples it equals $\mathcal J$.
\end{enumerate}
The sets of tuples in each conclusion can be chosen in common for
all choices of the observations on that product.
\end{theorem}

For instance, take just the identity at base two and prescribe only
the Haar limit. The construction gives compact sets of normal numbers.
Almost surely the difference of two independent samples is normal.
For a topologically generic pair its difference has every doubling
invariant probability as a circle limit, since such laws arise as
differences of two uniform coordinates by adding independent
uniform noise to one and using that noise as the other.
These alternatives hold even on supports of dimension zero.
\section{Why the two tests are necessary}\label{sec:necessary}

\subsection{Dyadic information}

For $\nu$ on a bounded cube let $Q_j(x)$ be the dyadic cube containing
$x$ at depth $j$. Put
\[
               b_\nu(x)=\liminf_j
                      \frac{-\log\nu(Q_j(x))}{j}.
\]
Then $\ddim\nu=\essinf b_\nu$ and $\udim\nu=\esssup b_\nu$ with
respect to $\nu$. For the lower bounds restrict to a set of positive
measure where the upper bound $2^{-jt}$ on cell masses holds from a
common depth onward. This works below the essential infimum inside
any positive-measure set, and below the essential supremum inside any
full-measure set. Balls meet a bounded number of comparable cells.
For the reverse bounds the set where $b_\nu<t$ is covered infinitely
often by at most $2^{jt}$ cells at depth $j$. Let $t$ decrease to the
corresponding essential bound.

For $X$ sampled from $\mu_i$ define its loss at depth $j$ by
\[
 z_j(X)=\max\{0,1+j^{-1}\log\mu_i(Q_j(X))\}.
\]
It lies in $[0,1]$. Truncation changes the value by $o(1)$ almost
surely, since cells of mass below $2^{-(1+\eps)j}$ have total mass
at most $2^{-\eps j}$. For independent samples at the positions of
$S$, let
\[
 F(T)=\limsup_j\sum_{k\in T}z_j(X_k),\qquad T\subset S .
\]
Products multiply cell masses. Consequently
\begin{equation}\label{eq:ess}
 L(T)=\esssup F(T),\qquad U(T)=\essinf F(T).
\end{equation}
This proves monotonicity. For subadditivity use
$F(S)\le F(T)+F(S\setminus T)$. For $U$ we use independence to
approach both essential infima at once.
The inequalities for $D$ follow from the elementary product bounds:
a cover of the old set can be extended over one more unit interval
at cost one dimension, and the product of two compact sets has
dimension at least the sum of their dimensions. For the latter take
products of Frostman probabilities at exponents below the dimensions,
using exponent zero for a zero-dimensional set.
This proves the preliminary conditions, including \eqref{eq:base}.

To see \eqref{eq:L}, choose a tuple with $F(S)>L(S)-\eps$ on which
all the subset bounds $F(T)\le L(T)$ hold. Take a simultaneous
limit of the losses along a subsequence realizing $F(S)$. This is
a feasible vector. Compactness gives the result as $\eps\downarrow0$.

\subsection{Copying positions in a positive event}\label{sec:copy}

Given a positive product-probability event in finitely many positions,
we can replace each position by any finite number of independent
copies and find a positive event where every transversal is in the
original event. Indeed find a rectangle of positive measure where
the relative probability of failure is smaller than the reciprocal
of the number of transversals. Such a rectangle exists by approximating
the event in measure by finite unions of dyadic rectangles and refining
to a common depth. Draw all the copies in their respective factors of
this rectangle, conditionally independently. The union bound proves
the assertion.

For each group in \eqref{eq:U}, apply this to the event
$F(\widehat G)\le U(\widehat G)+\eps$, making one copy for each
member of a class. The groups are disjoint so the combined event
has positive probability. Choose a tuple in it satisfying the
almost sure subset bounds and $F(S)\ge U(S)$. Along a subsequence
realizing $F(S)$ take a common limit of all the losses. It satisfies
the transversal bounds with error $\eps$. Compactness proves
\eqref{eq:U}.

For three positions of one color take one group with classes
$\{1,2\},\{3\}$. At a feasible vector,
\[
 x_1+x_2+x_3\le U_2+\min(x_1,x_2)\le U_2+ L_2/2.
\]
This gives \eqref{eq:first}. More generally copy once each of the
positions of type $\beta$ in a group of type $\alpha$,
where $\beta\le\alpha$. The sum on the extra copies, taking the
smaller in each pair as extra, is at most $L(2\beta)/2$. Thus
\begin{equation}\label{eq:pair}
                u(\alpha+\beta)\ge u(\alpha)+l(2\beta)/2 .
\end{equation}
More than one extra copy gives, for $k\ge2$,
\[
       u(\alpha+(k-1)\beta)\ge
       u(\alpha)+\tfrac{k-1}{k}l(k\beta).
\]
Here and throughout the largest type in a displayed inequality must
be prescribed.

\subsection{A metric inequality by copying a section}

One need not have dyadic cells, doubling bounds or finite ambient
dimension for the last inequality. We include a direct proof.

\begin{proposition}\label{prop:metric}
Let $\lambda,\rho,\nu$ be Borel probabilities on second countable
metric spaces $Z,X,Y$ respectively. Use the maximum metric on products.
For every integer $k\ge2$,
\begin{equation}\label{eq:jointcopy}
 \udim(\lambda\otimes\rho\otimes\nu^{\otimes k})
     \ \ge\ \udim(\rho\otimes\nu)+
           \tfrac1k\udim\lambda+
           \tfrac{k-1}{k}\ddim(\lambda\otimes\nu^{\otimes k}).
\end{equation}
In particular one can take $Z$ to be a point.
\end{proposition}

\begin{proof}
For a probability $\sigma$ let $E_s(\sigma)$ be the set where
$\sigma(\overline B(x,r))\le r^s$ for all sufficiently small
$r\ge0$, with $0^0=1$. This is a countable union of closed sets:
impose the condition for $r<1/m$ and note that a strict failure
persists on enlarging the radius a little and moving the center a
little. The complement has finite $\HH^s$ measure. Indeed at any
small scale choose disjoint violating balls below this scale whose
fourfold enlargements cover the complement. To do so take successive
radius bands of ratio two, choosing a maximal disjoint family in
each band among balls disjoint from the earlier ones. These families
are countable. Every unchosen ball meets one of at least half its
radius. The sum of the enlarged diameters to the power $s$ is at
most $8^s$.

Thus $E_s$ has positive mass if $s<\udim\sigma$ and full mass if
$s<\ddim\sigma$. Conversely, positive mass of $E_s$ implies
$\udim\sigma\ge s$, by restricting to one common range of radii and
applying the ball bound to any cover of a full set intersected with
this restriction.

Take $s<\udim(\rho\otimes\nu)$, $p<\udim\lambda$ and
$t<\ddim(\lambda\otimes\nu^{\otimes k})$, allowing exponent zero also
in case of equality. A positive set of $x$ has a positive section of
$E_s(\rho\otimes\nu)$. Thus with positive probability $(x,y_i)$
belongs to $E_s(\rho\otimes\nu)$ for all $k$ independent copies $y_i$ and an
independent $z$ belongs to $E_p(\lambda)$. We can also require
$(z,(y_i)_{i=1}^k)\in E_t(\lambda\otimes\nu^{\otimes k})$ since this
event has full probability. Write $D,A,B_i$ for the ball masses at
$z,x,y_i$ of a common sufficiently small radius $r$. Then
\[
 \left(DA\prod_i B_i\right)^k
   =\prod_i(AB_i)\cdot D\left(D\prod_i B_i\right)^{k-1}
   \le r^{ks+p+(k-1)t}.
\]
Apply the converse and let the exponents increase to the desired
values, possibly infinite.
\end{proof}

\begin{remark}[Several overlapping bounds]\label{rem:weights}
The ball argument also gives a useful rule for any finite product of
second countable metric probability spaces. Use groups and classes
as in \eqref{eq:U}, with identical spaces and laws within each class.
Give positive real weights to some transversals of the groups, and
independently to some arbitrary subsets of positions. Assume the
total weight using any one position is at most one. Then the upper
Hausdorff dimension of the product is at least the weighted sum of
the upper Hausdorff dimensions on the transversals and the lower
Hausdorff dimensions on the other subsets.

Indeed the event of regularity just below the upper dimension of a
transversal has positive probability. Copy it to all transversals of
that group as in Section~\ref{sec:copy}. Finite unions of measurable
rectangles approximate in product probability here too, by the
monotone class theorem. Intersect the resulting positive event with
the full events of regularity just below the lower dimensions.
Multiply all the ball estimates raised to their weights. Since a
ball mass is at most one, the product of the left sides dominates
the ball mass on the whole product. Conclude as before.
\end{remark}

\begin{proposition}\label{prop:three}
Through order three in one color the preliminary conditions,
monotonicity of $l_r/r$, and \eqref{eq:first} are sufficient.
In particular the smallest possible $u_3$ in the numerical example
of Section~\ref{sec:intro}, keeping the other five numbers fixed,
is $2$.
\end{proposition}
\begin{proof}
It suffices to check \eqref{eq:U}. The uniform assignment $U_r/r$
works through order two. At order three it works unless there
are two distinct classes in one group and $U_3>3U_2/2$.
For a group of size two with two classes and a separate singleton
use $U_2/2,U_2/2,U_3-U_2$. The last amount is at most $U_1$,
and the largest pair sum $U_3-U_2/2$ is at most $L_2$ by
$U_3\le U_2+L_2/2$ and $U_2\le L_2$.
For one group with a repeated class use
$U_3-U_2,U_3-U_2,2U_2-U_3$, repeating the first class.
The last entry is nonnegative by subadditivity and monotonicity of
$U$. The first two sum to at most $L_2$ and the transversal bound
is an equality. Taking $u_3=2$ in the example passes these tests,
with $h_r=u_r$.
\end{proof}

\subsection{Balancing class sizes}\label{sec:balance}

The number of tests can be reduced. In each group, among the classes
of any one color, it suffices to take sizes differing by at most one.
Indeed average the coordinates within each class, using convexity
and symmetry. To pass from sizes $a\ge b\ge2$ to $a+1,b-1$, keep
$b-1$ copies of the smaller of the two values and average the remaining
$a+1$. The resulting sum of the two class values does not increase.
All subset constraints are preserved by permutations and averaging
within the color. The operation reaches any desired partition from
the balanced one: in reverse, transfer a unit from a largest to a
smallest class as long as the difference exceeds one.

In one color the tests for a \emph{single group} have an explicit
form. Keep the preliminary conditions and \eqref{eq:L}. For $n>k$
write $n=qk+r$ with $0\le r<k$. If $r=0$ the test with $k$
classes is automatic. Otherwise the test is equivalent to
\begin{equation}\label{eq:single}
 \big((q+1)k-j\big)u_n\ge
       (k-r)l_j+(q+1)(n-j)u_k
 \qquad ((q+1)r\le j<n).
\end{equation}
For example $u_4\ge 2(u_3+l_3)/3$ and $u_5\ge(3u_2+l_4)/2$.

To see this, the uniform loss $U_n/n$ works if $U_n/n\le U_k/k$,
which includes the divisible case. Otherwise, assume the total is
exactly $U_n$, by scaling down if necessary. By symmetry we may
use the value $a$ on every member of the $r$ long classes, $b$ on
the other members. The budget $ra+(k-r)b\le U_k$ implies
\[
 a\ge a_0:=\frac{U_n-qU_k}{r}>\frac{U_n}n,\qquad
 b\le b_0:=\frac{(q+1)U_k-U_n}{k-r}<\frac{U_n}n .
\]
Here $b_0\ge0$ by subadditivity and monotonicity. Thus $a_0,b_0$
give the least possible sum of the $j$ largest losses for each $j$.
For $j\ge(q+1)r$ this sum is $U_n-(n-j)b_0$, and bounding it by $L_j$
gives \eqref{eq:single}. Smaller $j$ follow by monotonicity of
$L_j/j$. In the uniform case with $r>0$ the same displayed bound on
$U_n-(n-j)b_0$ follows from $b_0\ge U_n/n$.

\subsection{Why more than one group is needed}\label{sec:seven}

Here is a sharp example. In \eqref{eq:jointcopy} take $k=2$ and let
$\lambda,\rho,\nu$ be the second, third and first powers of the same
probability. We get
\begin{equation}\label{eq:seven}
                 u_7\ge u_4+(u_2+l_4)/2 .
\end{equation}
In this case each position is used exactly twice, with half weight
at each use. The first two rows below come from a single copied
event, the third from a separate positive event, and the last from
an event of full probability.
\[
\begin{array}{c|cc|ccc|cc|l}
\text{row}&z_1&z_2&x_1&x_2&x_3&y_1&y_2&\text{contribution}\\ \hline
  1&&&\bullet&\bullet&\bullet&\bullet&&u_4/2\\
  2&&&\bullet&\bullet&\bullet&&\bullet&u_4/2\\
  3&\bullet&\bullet&&&&&&u_2/2\\
  4&\bullet&\bullet&&&&\bullet&\bullet&l_4/2
\end{array}
\]
Use the following losses, with $D=0$ throughout:
\[
\begin{array}{c|rrrrrrr}
 n&1&2&3&4&5&6&7\\ \hline
 L_n&1&2&5/2&3&15/4&9/2&9/2\\
 U_n&1&5/4&9/4&9/4&13/4&7/2&9/2
\end{array}
\]
These numbers satisfy the preliminary conditions and \eqref{eq:L}.
They pass every single-group test. Indeed the only nonuniform cases
$U_n/n>U_k/k$ give the following values, which pass all the subset
bounds by summing the largest entries:
\[
\begin{array}{c|ccccccc}
 (n,k)&(3,2)&(5,2)&(5,4)&(6,4)&(7,2)&(7,4)&(7,6)\\ \hline
 (a_0,b_0)&(1,1/4)&(3/4,1/2)&(1,5/12)&(5/8,1/2)&
 (3/4,1/2)&(3/4,0)&(1,1/2)
\end{array}
\]
But $u_7=5/2$ violates \eqref{eq:seven}, which requires $21/8$.
The sharpest obstruction consists of two groups of sizes two and five
with class sizes $(1,1)$ and $(1,1,1,2)$. Equivalently, if $z$ is
the loss in the first group and $w$ the total loss on the repeated
pair, the overall sum is at most
\[
      z+U_4+w/2\le U_4+(U_2+L_4)/2=35/8 .
\]

We verify that changing $U_7$ alone to $35/8$ suffices. The uniform
vector works unless some group with $k$ classes has $U_k/k<U_n/n$.
If all other groups have just one class each, add their positions
to arbitrary classes of the offending group and use the single-group
test. A one-class bound here is just the coordinate bound one.
Up to order four this settles all cases. We list the cases that remain.
A group with $m$ positions and $k$ classes is denoted by $[m,k]$.
Lists give losses per position, with any repeated class placed first.
\begin{itemize}
\item At order five there must be a $[2,2]$ and a group of size two
or three. Give the first pair $5/8$ each. On the remainder use
$(3/4,3/4,1/2)$ for $[3,2]$ or $[3,3]$, and $(5/8,5/8,3/4)$
for $[2,2]$ and a singleton.
\item At order six only $[4,4]$ with $[2,2]$ remains. Give the
members of the groups $9/16$ and $5/8$ respectively.
\item At order seven only a group with four classes can cause a
conflict with another group of at least two classes.
For $[4,4]$ use $9/16$ each and give the other three
$(7/8,7/8,3/8)$ for $[3,2]$ or $[3,3]$, and $(5/8,5/8,7/8)$
for $[2,2]$ and a singleton. For $[5,4]$ use
$(7/8,7/8,11/24,11/24,11/24)$ and give the $[2,2]$ pair $5/8$
each.
\end{itemize}
Each list has the required total and satisfies the budgets and subset
bounds. This proves sharpness by Theorem~\ref{th:main}.
The distinction persists for infinite sequences: keep both losses
constant after order seven. In a test retain any seven positions
and extend a feasible assignment by zeros. Removing classes can
only decrease the relevant budgets by monotonicity. This works for
the original single-group tests and for all the corrected tests.

\subsection{The affine obstruction for different points}

The dimension constraint in Theorem~\ref{th:obs} follows from the
upper bound for $E$ in \cite{PN}. The necessity of \eqref{eq:D}
for an active affine entry follows from \cite[Section 4]{PN},
even for full mass. To see the extra necessity of \eqref{eq:S},
suppose $\Psi(N_j)\le N_j^{-\delta}$ along an unbounded sequence
and fix an affine entry $f(x)=ax+c$, $a\ne0$, at base $b$.
The probability is atomless since the integer coefficients tend to
zero. Indeed the Ces\`aro average of their squared moduli tends to
the probability of the diagonal on the circle.

In any relatively open part of the support use a smooth nonnegative
cutoff inside it to give a measure $\nu$ of positive mass. Expanding
the cutoff times $e(-\xi x)$ in a Fourier series on the unit interval
gives $\sup_{|\xi|\ge 2N_j}|\widehat\nu(\xi)|\ll_\nu N_j^{-\delta}$
by choosing the order of the tail estimate large. Take $n$ least
with $|a|b^n\ge 2N_j$ and $k=\lfloor\delta n/2\rfloor$.
A smooth periodic bump supported inside $(0,b^{-k})$, obtained by
scaling a fixed positive bump, has integral comparable to $b^{-k}$
and absolutely summable Fourier coefficients of uniformly bounded
total modulus. Its integral at $b^n f(x)$ against $\nu$ is positive
for all large $j$ by the preceding Fourier bound. The block of
cosines of the first circle character on $[n,n+k)$ then has average
tending to one at such a point. By subtraction one of the two
prefix averages at $n,n+k$ has absolute value bounded away from zero,
by a constant independent of the relatively open part.

Use two disjoint relatively open parts. The lengths are the same
for both, and we may choose the endpoint in each separately.
The strict inequalities are open. Taking a union over arbitrarily
late $j$ gives a dense open set of pairs in the product of these
two parts. Baire's theorem and compactness give a pair with two
non-Haar limits at comparable lengths, contradicting separation.
This argument uses just the block insertion from \cite[Proposition 4.1]{PN}.
\section{Paying for repeated positions}\label{sec:finite}

\begin{lemma}\label{lem:greedy}
Let $D$ be nonnegative, nondecreasing and subadditive, with
$D(0)=0$. For a finite list of positions $I$ of types $e_{c(i)}$
and positive multiplicities $n_i$, there are amounts
$0\le y_i\le D(e_{c(i)})$ such that
\[
   \sum_{i\in I} y_i\le D(I),\qquad
   \sum_{i\in I}n_i y_i\ge D\left(\sum_{i\in I}n_i e_{c(i)}\right).
\]
\end{lemma}
\begin{proof}
Give out $D(I)$ in order of decreasing multiplicity, filling each
position to its bound before passing to the next. For
$I_k=\{i:n_i\ge k\}$ the amount in these positions is
\[
         \min\left(D(I),\sum_{i\in I_k}D(e_{c(i)})\right)\ge D(I_k).
\]
Sum over $k$ and use subadditivity. The argument also applies when
$I$ is a sublist of a longer list whose total allowance is used.
\end{proof}

Apply the lemma in each group, taking the positions to be its classes
and the multiplicities to be their sizes. Assign $y_i$ to every member
of the corresponding class. Summing over the groups pays at least
$D(S)$ and satisfies all the transversal bounds with $U=D$.
This verifies \eqref{eq:U} for
$L(S)=\sum_{j\in S}D(e_{c(j)})$, for which \eqref{eq:L} is immediate.
If $L=U=D$ and \eqref{eq:L} holds, the transversal constraints
already belong to $\XX(S)$. This proves the reductions in
Corollary~\ref{cor:single}.

\subsection{A short proof for compact sets alone}

For each prescribed nonempty type form a group with one distinct
label per position of that type. Each label has the color of its
position. The groups are disjoint. Call an assignment of losses to
the labels admissible if every label of color $i$ gets at most
$D(e_i)$ and the sum in every group of type $\alpha$ is at most
$D(\alpha)$. Use only nonnegative assignments.

For any fixed list of labels of prescribed total type, allowing
repetitions, mark the labels that occur and use the lemma separately
on the marked labels of each group. Set all other losses to zero.
The resulting admissible assignment has sum over the list,
with repetitions, at least the loss prescribed for the list.
There are countably many lists. Use a schedule repeating each
assignment infinitely often.

Make a binary digit set for each label. In successive blocks whose
lengths dominate all preceding lengths by factors tending to infinity,
use the scheduled assignment. With loss $x$ fix to zero exactly
$\lfloor tx\rfloor$ of the first $t$ digits in the block for every
$t$, leaving the other digits free. At every prefix of the sets in
a witness group of type $\alpha$, at least $h(\alpha)$ times the
prefix length is free in total. Independent fair digits at the
free positions give dimension at least $h(\alpha)$ for this product.
Here a ball meets a bounded number of comparable closed cells, so
ambiguous expansions do not affect the estimate. For any list,
at the ends of its assigned blocks the total number of free digits
is at most $(h(\alpha)+o(1))$ times the prefix length. This gives
the upper bound.

Within each color take a union of translated scaled copies of the
corresponding compact digit sets, placed on disjoint intervals
converging to a single additional point, which is included. The
product of any fixed list of copies is bi-Lipschitz to the original
product. Countable stability and monotonicity of $h$ handle the
union and the additional points. This proves the set assertion
independently of the measure construction.

\subsection{An allocation used below}

Use two kinds of groups, each with a distinct label per position.
There is one group of each kind for every nonempty prescribed type.
We call them the $D$-groups and $U$-groups. All $U$-labels are called
ordinary, as are additional free labels which belong to no group.
The labels in the $D$-groups will be called reserved.

For any finite list of labeled entries of prescribed type $S$ we
can give each entry a loss $x_j\in[0,1]$ with the following properties.
\begin{enumerate}
\item In a $D$-group, the sum over its labels of the largest loss
assigned to that label is at most $D$ of the group type. Use zero
for missing labels. The corresponding assertion for $U$-groups
holds with $U$.
\item The losses on any sublist $T$ of ordinary entries sum to at
most $L(T)$.
\item The total is at least $D(S)$. If there are only ordinary
entries the total can be at least $U(S)$. If all entries are free
it can be $L(S)$.
\end{enumerate}
Indeed the reserved entries are treated by Lemma~\ref{lem:greedy}
group by group. For the ordinary entries use \eqref{eq:U} with
classes given by equal labels within each group, treating any
free entries as separate singleton groups. A missing label only
decreases the budget used in this test by monotonicity.
Combine the two estimates using $D\le U$ and subadditivity of $D$.
For free entries alone use \eqref{eq:L} instead. In a $U$-group
different occurrences of one label need not have the same value.
\section{Thinning inside a small interval}\label{sec:thin}

We first give the analytic tool for both realizations. We work on
$[0,1]$ and put $\|v\|_{\rm Lip}=\|v\|_\infty+\Lip(v)$.
All densities used as old densities will have support in $(0,1)$.
A transform of a function on $[0,1]$ is taken after extension by zero.
For a positive weight $W$ write
\[
               \|\nu\|_W=\sup_{\xi\in\R}W(\xi)|\widehat\nu(\xi)|.
\]
Weights will be either $(1+|\xi|)^{t/2}$ or
$1/\Psi(\max(1,|\xi|))$ with \eqref{eq:S}.

\begin{lemma}[A sparse smooth density]\label{lem:thin}
Fix $0<\beta<1$. For all sufficiently large integers $m$ there is
a nonnegative smooth periodic density $H=H_m$ of integral one
with the following properties.
\begin{enumerate}
\item Its closed support on $[0,1]$ meets $O(2^{\beta m})$
cells of depth $m$. For every interval $I\subset[0,1]$,
\[
  \left|\int_I (H-1)\right|\le C 2^{-\beta m},\qquad
  \int_I H\le C |I|^\beta .
\]
\item For $p\ge0$ integral, $\|H^{(p)}\|_1\le C_p2^{pm}$ and
$\|H\|_{\rm Lip}\le C 2^{2m}$. Also
\begin{equation}\label{eq:freq}
           \sup_{|\xi|\le 2^{4m}}|\widehat{H-1}(\xi)|
                    \le C m2^{-\beta m/2}.
\end{equation}
\item For any fixed $a,c>0$ and given functions
$0\le Z_n\le1$ with $\int Z_n\le C\e^{-cn}$ one can require
\begin{equation}\label{eq:rare}
              \int Z_n H\le \e^{-cn/2}
                       \quad\text{for every integer }n\ge am .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
In each of $M=2^{\lfloor\beta m\rfloor}$ equal dyadic intervals
choose one depth-$m$ cell independently and uniformly. Put mass
$1/M$ uniformly on it. Smooth the resulting density on the circle by
a fixed smooth probability kernel rescaled to radius $2^{-m-2}$.
This gives the derivative and support bounds. The discrepancy before
smoothing is at most $2/M$ on arcs, and smoothing averages translates.
For $|I|\ge 2^{-m}$ use discrepancy. For smaller intervals
use $\|H\|_\infty\le2^m/M$. This gives (i).

The expected density is one. Thus the total failure probability
in \eqref{eq:rare} tends to zero by Markov's inequality. At each
real frequency the transform of $H$ is the average of $M$ independent
complex random variables bounded by one, even for cells crossing the
cut in the circle after smoothing. For a centered real variable bounded
in absolute value by two the exponential moment is bounded by
$\cosh(2t)\le\exp(2t^2)$ by convexity. Applying this to the real and
imaginary parts with both signs gives failure probability at most
$4\exp(-c' m^2)$ for a bound $C m/\sqrt M$ at one frequency.
Use a mesh of step $2^{-m}$ and the absolute Lipschitz bound $4\pi$
on the transform difference. This proves (ii) and (iii) together.
\end{proof}

\begin{corollary}\label{cor:small}
For fixed $v\in C^\infty_c(0,1)$ the change $v(H_m-1)\,dx$
tends to zero in the weighted norm for every $0\le t<\beta$
and for every subpower weight. It tends to zero uniformly on
intervals, also for fixed Lipschitz $v$.
\end{corollary}
\begin{proof}
The interval assertion follows by integration by parts.
For $|\xi|\le 2^{(1+\delta)m}$, $0<\delta<1$, convolve
\eqref{eq:freq} with $\widehat v$, bounding the contribution
from outside the stated frequency range there by rapid decay.
Choose $\delta$ with $(1+\delta)t<\beta$. Above this cutoff
use $p$ integrations by parts and the bound $C_{p,v}(2^m/|\xi|)^p$
with $p\delta>(1+\delta)t/2$. Subpower weights are bounded by
a constant times any positive power weight.
\end{proof}

In the case $\beta=1$ always use $H=1$. Given finitely many disjoint
open patches in a color, take smooth cutoffs $\chi_b$ between zero
and one supported in them, each identically one on a neighborhood
of a designated compact core. The replacement for an old
nonnegative density $v$ is
\begin{equation}\label{eq:mask}
       v\left(1-\sum_b\chi_b+\sum_b \chi_b H_{m,b}\right).
\end{equation}
For a loss $x_b$ given by the finite allocation and a small positive
number $\eta$ use
\begin{equation}\label{eq:beta}
                    \beta_b=1-(1-\eta)x_b.
\end{equation}
In particular $\beta_b>0$ even if $x_b=1$. At the chosen depth
the support in core $b$ meets $O(2^{m\beta_b})$ cells.
At \emph{every} depth $j$ a cell meeting just this patch or none
has mass at most $C\|v\|_\infty 2^{-j\beta_b}$, taking exponent
one for no patch. These conclusions persist as upper bounds after
multiplication by functions between zero and one.
\section{The organization of the construction}\label{sec:scheme}

We describe the construction so that the arithmetic version can use
exactly the same choices of regions. First we explain the steps
without any orbit conditions.

\subsection{Densities and the order of choices}

Use disjoint open intervals with closures in the prescribed open
interval, one per color. Introduce finitely many colors at a time,
eventually all. In each start with a smooth probability density
compactly supported inside its interval. For each color we construct
a master measure $\lambda_i$. It is useful to have this measure
on the whole support even though the required $\mu_i$ will give
zero mass to the reserved regions.

There are rounds $n=1,2,\ldots$. In a round we perform a nonempty
finite list of steps. At each step the current data are finite and
only the colors introduced so far are used. In the plain construction
the current objects are smooth nonnegative densities $v_i$, initially
as above. At step $a$ prescribe an arbitrarily small positive budget
for the change in absolute mass of every interval in each current
color. We can enforce countably many successive requests that
\emph{the total of all future budgets} be below any given positive
tolerance, with finitely many new requests at any step. For example,
allocate to the $k$th step after a request at most $2^{-k}$ times
its tolerance. Keep this total below $1/4$ from the start of each color.

Here is the exact order of a step.
\begin{enumerate}
\item Specify the patches, their compact cores and the loss vector.
The closures of the compression patches lie inside the designated
open intervals,
with disjoint closures within each color. Denote the numbers of
patches, exponents, old density bounds and cutoff constants collectively
as the fixed data of the step.
\item Choose a new starting depth $J_a$, strictly larger than all
depths singled out previously, as large as needed for the estimates
in Section~\ref{sec:assembly}. Require also that the absolute interval
change is at most $2^{-a-J_a-6}$.
\item Use \eqref{eq:mask} simultaneously in all the colors at one
depth $m_a>J_a$, as large as needed, leaving a color with no patches
unchanged. The absolute interval budget follows from
Corollary~\ref{cor:small}. The extra Fourier budgets will be checked
in Section~\ref{sec:fourier}. There is no upper bound on $m_a$.
\end{enumerate}
A step with no compression is allowed. During round $n$ take
$\eta=\eta_n\in(0,1)$ tending to zero, for instance $1/(n+1)$.
The mass of each current density remains in $[3/4,5/4]$.
Uniform convergence of the continuous cumulative mass functions
gives atomless finite limits, denoted by $\lambda_i$, without
normalizing. The limiting support $K_i$ is contained in the closed
support at each completed step since the replacements are
multiplicative. For $J_a\le j<J_{a+1}$ the subsequent change on any
interval is at most $2^{-j}$ by the budget rule.

There is one modification of this description in the version with
orbit constraints. There the current object for choosing regions is
a bounded density, the limit of a family of possible exits from the
preceding step. One fixes the actual exit only after the next $J_a$
and budgets are set. The exits dominate that limiting density and
approximate it arbitrarily closely. The interval budget compares
successive limiting densities and the support restriction applies
to each actual finite exit. The precise construction, including
the available supremum bounds before $J_a$ is chosen, is given
in Sections~\ref{sec:visit}--\ref{sec:arith}.

\subsection{Two uses of a small interval}

A patch used to cover configurations is contained in the region
bearing its label. Its loss is chosen by Section~\ref{sec:finite}.
If it is a patch inside an ordinary region the bound
$x_b\le L(e_i)$ follows by testing a singleton. Inside a reserved
region the assignment of the lemma gives $x_b\le D(e_i)$.
These inequalities leave strictly positive room above the desired
Fourier exponent in \eqref{eq:beta} whenever $x_b>0$.

A second kind of step is used only in the arithmetic version.
One patch in a single color $i$ is allowed to make an orbit visit.
Only inside this patch may a point exceed the current tolerance
for deviation from Haar. For mass estimates charge a loss of $1-s_i$ on it.
This much is available inside \emph{every} region, because
\[
         1-s_i\le D(e_i)\le U(e_i)\le L(e_i).
\]
Thus this patch can cross boundaries. The bound with a strict
improvement on $s_i$ may use a smaller positive $\eta$ than
$\eta_n$, fixed for this step before $J_a$. Nothing is covered at
a prescribed compression rate in a visit step.
\section{Regions of positive mass}\label{sec:regions}

This section ensures that all three dimensions can be prescribed
even if they differ at a single color. Within each color the following
are required.
\begin{enumerate}
\item Each label in the $D$-groups has a reserved region of positive
$\lambda_i$-mass. Each label in the $U$-groups and at least one
free label have ordinary open intervals of positive $\lambda_i$-mass.
The regions are disjoint and cover the starting interval except
for at most countably many points.
\item The union $O_i$ of ordinary open intervals meets every open
set of positive $\lambda_i$-mass in positive mass.
\end{enumerate}
We explain why reserving positive mass creates no conflict with (ii).

\subsection{Assigning labels}

At the beginning of each round introduce the next finite batch
of groups, with all their colors introduced, so every group
eventually occurs. Give free labels to additional intervals as needed.
Use the current densities before any changes in this round.
Maintain one open interval of positive mass in each color for future
use. Split this interval into finitely many open intervals up to
endpoints. Give one positive-mass interval to each new label and
keep a new interval of positive mass and diameter at most $2^{-n}$
for future use. This is possible by atomlessness, for instance by
splitting into pieces of positive mass first and taking a small
subinterval of the last piece. Give any remaining intervals free
labels. Initially use the whole starting interval. This procedure
leaves only endpoints and at most one additional point per color.

Protect every positive interval used for a label by making all
future changes in interval mass sum to less than a quarter of its
present mass. Protect the interval kept for future use in the same
way until it is divided. For a reserved label the interval $B$
just chosen is its \emph{initial interval}. We take away open
subintervals of $B$ in the following procedure.

\subsection{Keeping the ordinary part dense}

For each initial reserved interval $B$ attend to a countable base
of open subintervals $V$ with closure inside it, repeating each
infinitely often. Handle only finitely many tasks in each round.
At a task do nothing if the current mass of $V$ is zero. If an
earlier removed interval meets $V$ in positive current mass, protect
this intersection by a new tolerance. Otherwise the finitely many
earlier removed intervals and their endpoints leave positive mass
in $V$. Choose a new open interval with closure in the remaining
open part, of positive but arbitrarily small current mass. Give
it a free label and protect its mass to within a quarter. If
the original mass of $B$ at assignment was $b$, take the current
mass removed at the $k$th removal in $B$ below $2^{-k-3}b$,
$k\ge1$. The remaining region of $B$ has positive final mass.
All requests are finite at a finite time. Removed intervals are
ordinary, and no new removals are made inside them.

If $\lambda_i(V)>0$, some late task on $V$ sees positive mass.
It secures positive final mass in the ordinary part of $V$.
The countable exceptional set has zero mass. This proves (ii).
At any finite stage the unused part of $B$ is relatively closed
in $B$. It contains the final reserved region and is disjoint
from the open intervals removed so far.

\subsection{The probabilities}

Take a smooth function $w_i$ on the line, zero off $O_i$ and strictly
positive on it. In fact use a sum of nonnegative smooth compactly
supported bumps inside the ordinary intervals, positive in total at
every point of $O_i$. The coefficients can be taken strictly positive
and as small as desired, ensuring convergence in each smooth norm.
Define
\begin{equation}\label{eq:mu}
                 \mu_i=w_i\lambda_i/\lambda_i(w_i).
\end{equation}
The coefficients will be fixed after the construction. By (ii)
the support is exactly $K_i$. The measure is concentrated on ordinary
intervals and there it has the same null sets as $\lambda_i$.
This is the only change of null sets used in passing from the
master measures to the required probabilities.
\section{Covering every tuple}\label{sec:construction}

At the beginning of round $n$, after the region choices, take
finitely many of the prescribed types on current colors, eventually
including each type in every round. Include types of size at most
$n$ only. In an ordinary interval use the compact core at distance
at least $1/n$ from its complement. In an initial reserved interval
$B$ use the corresponding compact core intersected with its unused
part at this stage. Any point in a final labeled region is in its
corresponding core for all sufficiently large $n$.

\subsection{From configurations to steps}

Consider every list of current labels having a type in this round,
with repetitions permitted. In the product of the indicated cores
consider tuples whose entries within each color are at mutual distance
at least $1/n$. This set of configurations is compact. Cover it by
a finite number of products of small open intervals. For each such
product use the closures of its intervals as the compact cores of
patches for one step as follows.
\begin{enumerate}
\item Use slightly larger open patches with disjoint closures within
each color. The closure of an ordinary patch lies in the ordinary
interval of its label. For a reserved patch its closure need only
lie in its initial interval $B$. Its extension into a removed interval
does not matter, since the actual core is chosen around a point of
the currently unused part. More precisely we choose all reserved
patches within distance $1/n$ of this unused part.
\item Require the total current mass of the closures of the patches
of this step in each color to be below $1/n$. The current mass here
is that at the start of the round. This is possible before taking
a finite subcover, since there are at most $n$ positions and the
current measures have no atoms. Choose also diameters below $1/n$.
\item Assign the loss vector of Section~\ref{sec:finite} to the
list of positions. Carry out one step \eqref{eq:mask} with these
patches and their cutoffs. Do this for each product of the finite
cover, using a different increasing depth each time.
\end{enumerate}
The same initial specification of patches is used throughout the
round, even if the masses on cores change during the round.
Impose from its start a future absolute interval budget with sum
below $1/n^3$. This bounds the final mass in the patches of
each step by $1/n+1/n^2$ in each color. For the arithmetic version
there are also finitely many single-patch visit steps chosen at the
start of the round with the same mass and diameter bounds.
If needed, include a step without any patches.

Thus every fixed tuple of distinct points in its final labeled
regions is treated in each sufficiently late round. The almost
sure estimates in the opposite direction will require the following
convention. Choose $J_a$ so large that no cell at depth $j\ge J_a$
can meet two patches in a given color, and that no such cell
meeting an ordinary patch can reach the complement of its interval.
For a fixed point in any ordinary interval, all cells containing that
point eventually miss all reserved patches. Indeed the interval is
either outside all initial reserved intervals or is an interval
removed at a finite time. In the second case use the $1/n$
neighborhood convention above. For a point in a reserved region,
no ordinary patch can affect its cell, and the cells eventually miss
the other initial reserved intervals. Finally, a patch can contain
or touch the cells of at most one position of a fixed tuple of
distinct points at every sufficiently late step.

\subsection{The upper estimates}

Fix a prescribed type $\alpha$. In any step covering a list of that
type the number of product cells of side $2^{-m_a}$ needed in the
corresponding cores is at most
\[
            C_a\,2^{m_a(|\alpha|-(1-\eta_n)\sum_b x_b)} .
\]
The constant is fixed before choosing $m_a$. Take $m_a$ large enough
to absorb it in $2^{m_a/n}$. For the entire list the loss sum is at
least $D(\alpha)$. For a list of ordinary labels it is at least
$U(\alpha)$, and for a list of free labels it is $L(\alpha)$.
Thus at any exponent strictly above $h(\alpha)$, $u(\alpha)$ or
$l(\alpha)$, respectively, the appropriate covering costs have a
summable tail, bounded by a geometric sum over the distinct depths.
There is no factor for the number of configurations in a round.

The first conclusion gives $\di K^\alpha\le h(\alpha)$.
For this assertion handle coincidences and countably many unlabeled
points by deleting the repeated or fixed entries. The corresponding
sets are Lipschitz images of products of smaller type. Use induction,
countable stability and monotonicity of $h$.
The second conclusion gives $\udim\mu^\alpha\le u(\alpha)$, since
the probabilities are atomless and concentrated on ordinary labels.
The third gives $\ddim\mu^\alpha\le l(\alpha)$ by using one
positive-mass free interval in each color. Coincidences have zero
product probability.
\section{The estimates at all intervening depths}\label{sec:assembly}

A chosen compression depth gives an upper bound. The reverse bound
must hold at all depths, including those between successive
compressions. We give the uniform estimates needed for this purpose.

\subsection{Depths assigned to a step}

For $J_a\le j<J_{a+1}$ and a cell $Q$ in color $i$ put $x(Q)=x_b$
if the cell meets a patch $b$, and zero otherwise. For a visit step
use the convention at the end of Section~\ref{sec:scheme}.
In a compression step we have
\begin{equation}\label{eq:percell}
 \lambda_i(Q)\le C_a 2^{-j(1-(1-\eta)x(Q))}+2^{-j}.
\end{equation}
Indeed this is the interval estimate for \eqref{eq:mask} and the
subsequent absolute interval budget. The constant only uses data
available before $J_a$. In the arithmetic version we verify the
same estimate with $0<\eta\le\eta_n$ also in a visit step.

For each round let $\delta_n$ be the minimum of $1$ and all strictly
positive values of $D,U,L$ on the finite list of types considered
in this round. Increase $J_a$ in round $n$ until
\begin{equation}\label{eq:epsilon}
 \lambda_i(Q)\le
    2^{-j(1-(1-\eta)x(Q)-\eps_a)},\qquad
 \eps_a=\eta\delta_n/(8n),\qquad
                  \eta\delta_n J_a\ge n .
\end{equation}
This follows from \eqref{eq:percell}. Also for each currently
considered type with $D(\alpha)>0$, require for all $j\ge J_a$
\begin{equation}\label{eq:gg}
           g_\alpha(2^{-j})\ge
                 2^{-j(h(\alpha)+\eta\delta_n/4)} .
\end{equation}
This is a finite list of requests at the step.

\subsection{Reading the three lower bounds}\label{sec:apply}

First take a tuple of distinct points, one in each reserved region
of the $D$-group of type $\alpha$. At every sufficiently late
compression step the losses on their cells sum to at most
$D(\alpha)$. Indeed the positions affected are a partial transversal
of the classes in that group. Each patch touches at most one of
the cells and a point receives a charge only from its own label.
The same estimate holds for a tuple in the $U$-group of that type
with $U(\alpha)$ in place of $D(\alpha)$. For an arbitrary tuple
of distinct points in ordinary intervals the sum is at most
$L(\alpha)$ by the subset inequalities. At a visit step at most
one point of the tuple can be charged, and the loss is at most
$D(e_i)$ in its color. Hence the three estimates still hold.

For each of these cases, with $F$ equal to $D,U,L$ respectively,
the master product mass of the containing cell is at most
\begin{equation}\label{eq:prod}
            2^{-j(|\alpha|-F(\alpha)+\eta F(\alpha)-n\eps_a)}
\end{equation}
for every sufficiently large $j$. The threshold may depend on the
tuple. The first two cases each describe sets of positive master
product measure, and the second has positive $\mu^\alpha$-mass.
The third has full $\mu^\alpha$-mass. By \eqref{eq:mu}, using
boundedness of the finitely many factors, these give the three
reverse dimension bounds as in Section~\ref{sec:necessary}.

If $F(\alpha)=D(\alpha)>0$, then
\eqref{eq:gg}--\eqref{eq:prod} bound the product cell mass by
$o(g_\alpha(2^{-j}))$, uniformly once the starting depth is fixed.
For a positive-measure subset one can take a further subset of
positive measure with a common starting depth. Restrict the measure
to that subset. Any set of diameter $t$ meets at most $4^{|\alpha|}$
cells of side $2^{-j}\le t<2^{-j+1}$, so its outer measure is
$o(g_\alpha(t))$. Taking covers gives infinite gauge measure.
The identical argument on ordinary tuples applies whenever
$L(\alpha)=D(\alpha)>0$, and then works in every relatively open
subset of $K^\alpha$ by full support. This proves the local
assertion in Corollary~\ref{cor:largest}.

\subsection{Full entropy at each depth}

A more direct consequence of \eqref{eq:epsilon} is that in each
color all but a vanishing fraction of the mass sees the full
one-dimensional rate at a given depth. In fact all the exceptional
cells are in the patches enlarged by $2^{-j}$ on each side.
By the choice at the beginning of the round, the mass in their
closures is at most $1/n+1/n^2$. To avoid paying for many
endpoints one may require the same small bound on slightly enlarged
intervals when choosing the finite covers, and then choose $J_a$
large enough to stay in these enlargements. The mass bound passes
to $\mu_i$ up to a fixed factor by \eqref{eq:mu}. Thus
\[
 \mu_i\{x:\mu_i(Q_j(x))>2^{-j(1-\eps)}\}\longrightarrow0
                          \qquad(\eps>0).
\]
This proves the entropy assertion by summing information on the
complement. Products have the analogous estimate with the ambient
dimension in place of one.

For completeness, for fixed $0<\theta<1$ and $\eps>0$ take a
finite geometric grid of integer depths in $[\theta k,k]$, using
rounding and endpoints so that every integer $j$ in the range has
a predecessor $i\le j$ with $i\ge(1-\eps)j$. The number of grid
depths is bounded independently of $k$. Remove the exceptional
cells at these depths from the product probability. The removed
mass is $o(1)$. By the ancestor bound the remaining measure has
cell masses at most $2^{-j(1-\eps)(|\alpha|-\eps)}$ throughout
the range. Including a bounded number of extra depths at either end
does not change this argument. Thus for all sufficiently small
$\delta$ every cover with diameters between $\delta^{1/\theta}$ and
$\delta$ has cost bounded below by a positive constant at this
exponent, using comparable cells as before. This proves both
intermediate dimensions are full, including the single-scale
version at $\theta=1$. Every positive-outer-measure set has full
upper box dimension by the same single-depth estimate. Countable
stability in the cover characterization gives full packing dimension.
\section{Sharp Fourier decay in the product problem}\label{sec:fourier}

For now no orbit visits are made. For a fixed color drop the index
on interval measures. Abbreviate the three marginal dimensions
$l(e_i),u(e_i),h(e_i)$ by $l,u,h$. For a positive exponent $t$
use the weight $(1+|\xi|)^{t/2}$, and for zero use
$1/\Psi_i(2\max(1,|\xi|))$. We say a measure has vanishing weighted
tail if its transform times the weight tends to zero at infinity.
A series of such measures summable in the weighted norm retains
this property whenever the transforms sum to the transform of the
limit. All the smooth densities at finite stages have it.

\subsection{The master measure and ordinary labels}

For the master density use exponent $l$. Every patch with positive
loss has $\beta_b>l$, since $x_b\le L(e_i)$ on ordinary labels and
$x_b\le D(e_i)$ on reserved ones. Corollary~\ref{cor:small} gives
arbitrarily small changes in the weighted norm by increasing $m_a$.
Keep them summable. Weak convergence identifies the transform of
the limit, so $\lambda$ has vanishing weighted tail.

Multiplication by a fixed smooth compactly supported bump preserves
this conclusion, with $1/\Psi_i(\max(1,|\xi|))$ now used for exponent
zero. Indeed convolve with its rapidly decreasing transform, splitting
at half the frequency. At exponent zero use
$\Psi_i(2|\xi-y|)\le\Psi_i(|\xi|)$ when $|y|\le|\xi|/2$.
Choose the positive coefficients in \eqref{eq:mu} small enough that
the norms of the weighted transforms of these terms are summable.
This proves the first decay requirement for $\mu_i$.

In the interval of the singleton $U$-group in this color choose
a nonnegative smooth compactly supported bump of positive current
integral at assignment. Track the current density multiplied by
the bump. Protect its integral by summable small changes.
A compression patch of this very label has $x_b\le U(e_i)$, but
we must also take account of any other patch meeting the bump.
Other ordinary patches lie in disjoint intervals, and a reserved
patch has $x_b\le D(e_i)\le U(e_i)$. Thus every positive loss
acting on this density has $\beta_b>u$. Require summably small
changes at exponent $u$. Its limit after normalization is a
probability absolutely continuous with respect to $\mu_i$ with the
asserted decay.

\subsection{Reserved labels}

On the initial interval $B$ of the singleton $D$-group use a
smooth nonnegative bump of positive integral against the density
at the time of assignment, bounded by one. Keep a second density
equal to the current density times this bump and a smooth factor
initially equal to one. When a new ordinary interval is removed
from $B$, multiply this factor by $1-\phi$, with $\phi$ a rescaled
smooth cutoff between zero and one, identically one on the removed
interval, supported in a concentric interval of at most three times
the length.

This change costs arbitrarily little at exponent $h$. Indeed if
the length is $b$, the removed density has mass $O(b)$ and total
variation as a function $O(1)$, with constants depending on the
old smooth functions. Its transform is bounded by
$C\min(b,|\xi|^{-1})$. The weighted cost tends to zero, also at
$h=1$ or with a subpower weight. We were free to choose $b$ arbitrarily
small while removing a nonempty interval of positive mass. Make the
sum of these costs less than a quarter of the initial integral
times the weight at zero.

At each later compression step multiply this second density by the
same factor as the master density. Ordinary patches cannot affect it,
since within $B$ it vanishes on every current ordinary interval.
Every relevant positive loss has $\beta_b>h$. Require the sum of
the corresponding weighted costs to be just as small. The second
densities are dominated by the master densities. Any weak limit has
positive mass, is dominated by $\lambda$, and has vanishing weighted
tail at exponent $h$. Normalize it. All choices used here add only
finitely many requests at a given step, at times when the relevant
lengths and depths are still free. This finishes the proof of
Theorem~\ref{th:main}.
\section{Visiting prescribed orbit laws}\label{sec:visit}

We now prove Theorem~\ref{th:obs}. We omit the extra decay
requirements of Section~\ref{sec:fourier}. The weight for a color
is everywhere $W(\xi)=1/\Psi_i(2\max(1,|\xi|))$. All estimates in
this section are for that color. Constants may depend on the fixed
finite data of a step.

\subsection{Finite tests and the one-visit input}

At each round choose finite families of observations in all current
colors, finite lists of character tests on $\bhat\times\T$ and a
comparison factor $q$. Exhaust the lists and the characters, let
$q$ increase to infinity and let the tolerance $\eps$ decrease to
zero. The time variable for a test will be $t\ge1$. Test every
choice of lengths in $[t/q,qt]$. The distance between measures here
is the largest discrepancy in the finite tests, and we take the
maximum across observations. There are two requirements at one point.
\begin{enumerate}
\item All entries are close to $\mH$.
\item The tuple is close to the union of the sets obtained by letting
one entry run through its prescribed set and keeping the others at
$\mH$.
\end{enumerate}
For each use a Lipschitz cutoff $V_t$ between zero and one, identically
one through distance $\eps/4$ and zero from $\eps/2$ on. Write
$V_t^0,V_t^1$ respectively. Empty tests have cutoff one. Both satisfy
\begin{equation}\label{eq:Haar}
             \int(1-V_t)\le C\e^{-ct},\qquad
             \|V_t\|_{\rm Lip}\le C\e^{Ct}.
\end{equation}
Indeed a fixed character average under Lebesgue probability in
the circle coordinate can be approximated to a fixed tolerance
by averages of functions of a fixed number $k$ of base-$b$ digits.
Splitting into time classes modulo $k$ gives independent summands,
with deterministic phase weights. The mean discrepancy from residues
is $O(1/t)$ for fixed tests. The exponential bound follows as in the
proof of Lemma~\ref{lem:thin}. Pulling a measurable exceptional
set of length $d$ back through any fixed nonconstant analytic function
costs at most $C d^{c'}$: off radius-$r$ neighborhoods of finitely
many critical points the derivative has size at least $c r^C$.
Use the monotone branches and optimize $r$. Sum over the finitely
many coordinates and $O(t)$ lengths. The Lipschitz estimate follows
by differentiating the tests. See also \cite[Section 6]{PN}.

We use the following additional input only for a visit to a target
in one active observation $(b,f)$. This is the single-step construction
of \cite[Sections 8--9, Lemma 9.1]{PN}, with no need here for
the optional complexity cutoffs. With $s=s_i<1$ there are constants
$s<s'<1$, $0<\kappa<1<A<C_0$, $c,C>0$ and an integer $R\ge1$.
For every sufficiently large multiple $m$ of $R$ there is a nonnegative
Lipschitz $G_m$ with
\begin{align}
 \left|\int_I(G_m-1)\right|&\le C\e^{-cm},&
 \int_I G_m&\le C |I|^{s'},&
 \|G_m\|_{\rm Lip}&\le C\e^{Cm},\label{eq:G}\\
 \int (1-V_t^1)G_m&\le C\e^{-ct} &&(t\ge1).\label{eq:Gdelete}
\end{align}
The first two estimates are on every interval. On the support
of $G_m$ the second cutoff is identically one for
$\kappa m\le t\le C_0m$. At a fixed length $r_m\in[m,Am]$ the
chosen coordinate is within $\eps$ of its target and the others
are within $\eps$ of Haar. If $f$ is nonaffine one has in addition
\begin{equation}\label{eq:curve}
 \sup_\xi|\widehat{v(G_m-1)}(\xi)|
                        \le C \|v\|_{\rm Lip}\e^{-cm}
\end{equation}
for every Lipschitz $v$. The constants, including $s'$, are fixed
\emph{before} $m$ is chosen. In that construction the finite chain
from Haar to the target and back has fixed length at the given
accuracy. The initial free digits give a strict improvement on $s$
for this chain. The value of the improvement may tend to zero from
one round to the next. We need no rate of convergence.

\subsection{The cost of the cutoffs}

If a signed density $z_t$ has $L^1$ norm at most $C\e^{-ct}$
and Lipschitz norm at most $C\e^{Bt}$, then
\begin{equation}\label{eq:small}
                       \|z_t\,dx\|_W\le C'\e^{-c't}
\end{equation}
for some $c'>0$. Below $\e^{(2B+2)t}$ use \eqref{eq:S} and the
mass bound. Above it use integration by parts and
$W(\xi)\ll (1+|\xi|)^{1/2}$. The same proof works if the mass
bound is replaced by a bound on the transform of that size up to
the cutoff.

Let $K$ be the first test time of the step and
$P^i_{K,N}=\prod_{t=K}^N V_t^i$, $i=0,1$, allowing an empty product.
For the present assume the old density $v$ satisfies
\begin{equation}\label{eq:entry}
             \|v\|_\infty\le C_*,\qquad
             \|v\|_{\rm Lip}\le\e^{B_* K}
\end{equation}
for fixed $C_*,B_*$. The successive differences when multiplying
by the cutoffs have $L^1$ norm at most $C C_*\e^{-ct}$ by
\eqref{eq:Haar}, and Lipschitz norm at most $C'\e^{B't}$ since
all cutoffs are bounded by one. A fixed smooth localization of $v$
is allowed here and below. By \eqref{eq:small} the total weighted
change is as small as desired for large $K$, uniformly in $N$,
including $N=\infty$. At infinity take the decreasing product and
use dominated convergence.

\subsection{Compression with the all-Haar requirement}

In a compression step multiply \eqref{eq:mask} by $P^0_{K,N}$.
First take $K$ large as just described. With $K,v$ now fixed take
$m$ arbitrarily large. For each nontrivial factor $H=H_{m,b}$ use
\eqref{eq:rare} for $Z_t=1-V_t^0$ from $t\ge a_0m$ onward,
where $a_0>0$ is fixed and small. The successive cutoff differences
beyond $p=\lfloor a_0m\rfloor$ for the terms containing $H$ have
exponentially small $L^1$ norm in $t$ and at most exponential
Lipschitz norm in $t$ since $m\ll t$. Thus \eqref{eq:small} controls
their sum. For the early part it remains to estimate
\[
                 v\chi_b P^0_{K,p}(H-1).
\]
For $z=v\chi_b P^0_{K,p}$, $\|z\|_{\rm Lip}\le C_v\e^{C a_0m}$.
The zero extension satisfies
$\|\widehat z\|_1\ll\|z\|_{\rm Lip}$ by Cauchy--Schwarz and
Plancherel applied also to the derivative. The portion of this
integral above $2^{3m}$ in absolute frequency is
$O(2^{-3m/2}\|z\|_{\rm Lip})$ by the same argument.
Convolve with $\widehat{H-1}$ using \eqref{eq:freq} and the trivial
bound two. This gives an exponentially small bound for $|\xi|\le
2^{3m}$ on taking $a_0$ sufficiently small. Above $2^{3m}$ one
integration by parts costs $C_v\e^{C a_0m}2^{2m}/|\xi|$.
The weighted cost therefore tends to zero by \eqref{eq:S}.
The absolute interval change is small by Lemma~\ref{lem:thin}
and \eqref{eq:Haar}, \eqref{eq:rare}, or by integration by parts
for the early term and the same $L^1$ bounds for the others.
The support and interval upper bounds of \eqref{eq:mask} survive.

\subsection{One small region visits a target}

Use a smooth cutoff $\chi$ supported in the patch and identically
one on a neighborhood of its compact core. In the visiting color
make the replacement
\begin{equation}\label{eq:visit}
 v(1-\chi)P^0_{K,N}
       +v\chi\sum_m w_m G_m P^1_{K,N},
 \qquad w_m>0,\quad \sum_m w_m=1 .
\end{equation}
Other colors use $vP^0_{K,N}$. The sum is finite. For a finite
exit take $N>C_0\max m$, with $K<\kappa \min m$.
Every point in the core remaining in the support therefore makes
the visit at some $r_m$. The support outside the patch has the
all-Haar requirement. On the patch the weaker requirement holds
everywhere. Both statements use the closed supports of finitely
many summands. The cutoff equal to one near the core excludes
leakage from the first term.

For clarity we give the frequency argument from \cite[Section 11]{PN}
in this notation. Set $z=v\chi$. At low and moderate frequencies
split $zG_mP^1_{K,N}-z$ as
\[
 zP^1_{K,p}(G_m-1)
             +z(P^1_{K,p}-1)+zG_m(P^1_{K,N}-P^1_{K,p})
              \qquad(p=\lfloor a_0m\rfloor).
\]
The second term has the small weighted cost already proved.
The last has $L^1$ norm $O_v(\e^{-c p})$ by \eqref{eq:Gdelete},
sufficient up to $\e^{Bm}$ for every fixed $B$.
The first has transform bounded by
$C_v(1+|\xi|+\e^{C a_0m})\e^{-cm}$
by \eqref{eq:G}. Choose $a_0$ small and then $a>0$ small to
cover $|\xi|\le \e^{am}$. In the nonaffine case use
\eqref{eq:curve} to cover the remaining frequencies up to $\e^{Bm}$.
For $|\xi|>\e^{Bm}$ first remove the successive differences for
$t>C_0m$ using \eqref{eq:Gdelete} and \eqref{eq:small}.
The remaining Lipschitz norm is $O_v(\e^{C'm})$ independently
of $B,N$. Choose $B>2C'+2$ to finish by integration by parts.
The absolute interval change is small by \eqref{eq:G} and
\eqref{eq:Gdelete}. This also handles $N=\infty$.

Thus only in the affine case need we pay for the band
$\e^{am}<|\xi|<\e^{Bm}$. Take one $m$ for a nonaffine visit.
For an affine visit take a sufficiently late geometric sequence
of multiples of $R$ with fixed integer ratio larger than $B/a$.
On this progression $\sum_m\Psi_i(2\e^{Bm})=\infty$ by
\eqref{eq:D} and monotone integral comparison in the variable
$\log\log t$. We can therefore choose finitely many weights
$w_m\le \rho\Psi_i(2\e^{Bm})$ summing to one for any $\rho>0$.
The bands are disjoint. The unweighted change on any band is
bounded by a fixed constant from the masses. The other terms
have arbitrarily small weighted cost. This proves the required
summable estimates.

The interval masses in \eqref{eq:visit} are at most
$C C_* |I|^{s'}$, with exponent one off the patch. Hence
\eqref{eq:percell} holds with the claimed loss $1-s_i$, taking
$0<\eta\le\eta_n$ small enough that
$s_i+\eta(1-s_i)\le s'$. Neither the number of terms nor the
largest $m$ occurs in this choice.
\section{Matching the two schedules}\label{sec:arith}

\subsection{Choosing the exit}

In a round insert finitely many visits to targets in the active
observations. For each active entry visit every member of a countable
dense subset of its prescribed set repeatedly, including Haar.
Take the relevant step data as in Section~\ref{sec:visit}. For a
given visit in a color cover its whole closed starting interval
by finitely many compact cores of patches small in mass and diameter
as in Section~\ref{sec:construction}, one patch per step. This cover
exists by atomlessness. Cutoffs near the two endpoints can be defined
on the line. Outside the original compact support they have no
effect. Also include a step imposing the all-Haar cutoff in every
color, with no compression, in each round.

Here are the details ensuring there are no gaps in the tested lengths.
After all choices at one step except its exit, its densities $v_N$
are defined for every sufficiently large common last length $N$,
and for $N=\infty$. There are only finitely many current colors.
For fixed step choices
\[
 \sup_N\|v_N\|_\infty<\infty,\qquad
 \|v_N\|_{\rm Lip}\le \e^{B_*(N+1)}\quad(N\text{ large})
\]
for a fixed $B_*$. The product rule proves the second bound because
each cutoff is at most one and all the factors other than the
cutoffs have already been fixed. Moreover $v_N\to v_\infty$ in
$L^1$ and in the weighted norm with exponentially small errors,
by the successive late difference estimates. This includes
the cases with only the all-Haar cutoff and with no observations
tested yet.

Use $v_\infty$ for the choices of regions, tolerances and patches
at the next step. Its support can only be smaller than each of the
finite supports under consideration. Use the uniform supremum bound,
not a future Lipschitz norm, for the constants in
\eqref{eq:percell}. Choose $J_a$ and all the budgets for this next
step. Now take the preceding $N$ so large that the change from
$v_\infty$ to $v_N$ uses less than half these budgets and that
$K=N+1$ satisfies every entry requirement for the next step with
the indicated fixed $C_*,B_*$. Only now set $v=v_N$ and take
the new compression or visit depths sufficiently large to meet the
remaining budgets. A newly introduced color starts with its initial
density and the same $K$. The first $K$ is free.
In particular large Lipschitz norms of the actual entries do not
constrain $J_a$ or the spacing of the visit bands. For visits require
$J_a$ to exceed all earlier chosen compression and visit depths
and all the new $m$ to exceed $J_a$.

The limiting densities at the exits thus follow the entire budget
scheme. Their measures have vanishing weighted tails in the limit
since we start from smooth densities and the weighted changes are
summable, with the change at a single step approximated in that norm
by a difference of Lipschitz densities. The final master support
lies in the support at every actual finite exit. All mass and
dimension arguments of Sections~\ref{sec:regions}--\ref{sec:assembly}
apply. The bump argument for \eqref{eq:mu} from
Section~\ref{sec:fourier} gives the requested real-frequency bounds.

\subsection{All distinct points}

Fix a finite list of distinct support points. All are in current
colors from some round on. In every sufficiently late step the
visiting patch, if present, has diameter smaller than the least
separation of two points in the same color. Thus at every tested time
at most one point can be outside the all-Haar condition.
For this point at most one observation can deviate, in the sense
of the distance to the prescribed union. The finite exits test
adjoining ranges $[K,N]$. Since the families and comparison factors
exhaust the data, the closedness of the prescribed unions and the
determining character tests prove the inclusion in the separation
condition. The other inclusion follows from the visits on the compact
cores. The fixed point making a visit lies in one such core on
each scheduled round. Its length $r_m$ is inside the tested range
and the other points are then close to Haar at the same length.
Use a diagonal choice for arbitrary targets, and the all-Haar
steps for that tuple. This proves Theorem~\ref{th:obs}.
\section{Independent samples at a common time}\label{sec:joint}

We prove Theorem~\ref{th:typical} by adding requirements to the
construction. Every cluster law in \eqref{eq:common} is invariant
by the endpoint argument. For distinct points it belongs to
$\mathcal J$ by separation. For (i) it suffices to prove that
every character involving at least two circle coordinates has
average tending to zero. Indeed the remaining characters use only
the phase and one circle, and the visits realize all the allowed
marginals. It is enough to work with the master measures since
the final probabilities are absolutely continuous with respect
to them.

\subsection{A test on products}

Fix a finite product with one chosen observation per position,
an integer frequency vector $h$ with at least two nonzero entries
and a phase character $v_t$. Write
\[
 B_k(x)=\left|k^{-1}\sum_{t<k}v_t
               e\!\left(\sum_j h_j b_j^t f_j(x_j)\right)\right|.
\]
For any position $i$ with $h_i\ne0$ and all fixed values of the other
coordinates, the length of the exceptional set $B_k>\eps$ in that
coordinate is at most $C\e^{-ck}$, uniformly in those values. This
is the proof of \eqref{eq:Haar} with arbitrary weights of modulus
one. Include finite lists of these tests at each round, eventually
each test with each positive rational threshold. At round $n$ use
only tuples whose entries of the same color are mutually more than
$2/n$ apart. This restriction is eventually immaterial for every
distinct tuple.

At step $a$ we can make the product mass at the actual exit of the
event that $B_k>\eps$ for \emph{some} $K\le k\le N$ on such tuples
at most $2^{-a}$ per test. In fact use the union over all $k\ge K$.
For a visit step at most one position can lie in the visiting patch.
Partition according to which, if any, lies in it. In each case
integrate in a nonzero-frequency position outside the patch, where
the new density is bounded by the old supremum $C_*$. The masses
in the remaining variables are bounded. Thus the cost tends to
zero exponentially in $K$. The case with only Haar cutoffs is
immediate as well.

At a compression step use independent choices for the random factors
of Lemma~\ref{lem:thin} in distinct patches. At any fixed separated
tuple the values of the random replacement factors are independent
and have mean one. Indeed no two positions use the same patch.
Drop the cutoffs, take expectation and integrate the event under
the old product densities. The resulting bound is $C'\e^{-cK}$.
By first increasing $K$, Markov's inequality puts the total failure
probability below $1/4$ for the finite list. For large $m$ all the
requirements of Lemma~\ref{lem:thin} hold simultaneously with
probability tending to one. This gives the required choice for
any finite exit or for the infinite product of cutoffs.

\subsection{Transferring old tests}

The upper endpoint $N$ is not known when the bound is obtained.
After it is fixed, save a continuous function between zero and one
majorizing the event with threshold $2\eps$ and distances greater
than $3/n$, vanishing outside the event just estimated. This uses
only finitely many $k$. At subsequent steps require the integrals
of these nonnegative functions to increase by at most $2^{-b}$
at step $b$. The comparison here is between \emph{actual finite}
exits. Given the preceding finite exit, the new densities before
the cutoffs converge weakly to it as the new depths grow, by the
interval discrepancy estimates. The same holds for every fixed
finite product by approximation by sums of products of continuous
functions. Every new cutoff can only decrease the integral.
Thus these one-sided tolerances are available for all previously
saved functions, however fine their dependence on the old $N$.
No exponential rate in $N$ is required from the next step.

The actual exits converge to the same weak limit as the limiting
densities used for the budgets, by Section~\ref{sec:arith}. Each
saved function therefore has integral at most $2^{1-a}$ in the limit.
The summable bound, the adjoining ranges of times and atomlessness
give the asserted cancellation almost surely. To use this proof
with the extra visits below, simply count them as visit steps.

\begin{remark}
For Corollary~\ref{cor:largest} alone there is a shorter route.
Use only the visit and all-Haar steps, with the master probability
itself on one interval, no assignments of labels and no compression
steps. At every depth there is at most one small patch where a
cell can fail the full rate bound, and there it retains the strict
one-step improvement on $s$. For a fixed distinct tuple this gives
\eqref{eq:prod} directly with loss $1-s$. It also gives a direct
proof of (i). At a common depth $\lceil Ck\rceil$ with $C$ large,
$B_k$ changes by $o(1)$ within one cell in any variable. For a
nonzero-frequency position in a cell of mass at most
$2^{-(1-\delta)\lceil Ck\rceil}$, the conditional exceptional
probability costs at most a constant times $2^{\delta\lceil Ck\rceil}
\e^{-ck}$ by the interval estimate for $B_k>\eps/2$.
At least one such position is available eventually, and a sufficiently
small fixed $\delta$ gives summability.
\end{remark}

\section{Topologically generic joint laws}\label{sec:generic}

The difficulty in (ii) is that a desired correlation may require
exponentially unlikely pairs, even when both marginals are uniform.
We insert such visits in open rectangles. They need only have positive
probability at one step, however small.

\subsection{A word estimate}

Fix finitely many tests on $\bhat\times\T^r$ of norm at most one,
with time modulus $M$ and a common Lipschitz bound in the circle
variables. Every test may be approximated by these. If two length-$q$
words in base $b$ differ in at most $\delta q$ positions, changing
one to the other, with arbitrary tails, has total effect at most
$C(\delta q+1)$ on the first $q$ observations of a test. Indeed
the contribution of a changed digit to the earlier positions
sums to a bounded geometric series, as does the entire new tail.

For every fixed $\delta>0$, if a family of $b$-ary words of length
$q$ has uniform probability $2^{-o(q)}$ or larger, the uniform
probability of distance greater than $\delta q$ from it in Hamming
distance is at most $\exp(-c_\delta q)$ for all sufficiently large
$q$. To see this expose the independent digits successively in the
conditional expectation of distance to the family. A one-digit
change costs at most one, so each mean-zero increment is bounded
by one. Iterating the conditional $\cosh$ bound gives both tails
at displacement $t$ bounded by $\exp(-t^2/(2q))$. Since distance
zero has probability at least $2^{-o(q)}$, the expected distance is
$o(q)$. This proves the estimate.

\subsection{All uniform marginals}

For a joining $\gamma\in\mathcal J$ with all phase-circle marginals
$\mH$, condition it on phase zero modulo $M$. Draw from this law
the joint words of length $k$, a large multiple of $M$. We always
use the floor-selected expansion. Their contribution over the block
to the tests, in expectation, approximates the integrals against
$\gamma$, with error $O(1/k)$ uniformly over continuations.
Indeed the conditional probabilities cycle by invariance, and
replacing tails costs $O(1)$ per block. Each individual word
is uniform. Concatenating independent such blocks, the tests are
close to their target with high probability for a long concatenation,
by applying the variance bound to the block statistics with fixed
tails.

Inside any relatively open part of a support choose a smaller part
of positive probability inside an interval where its observation
has derivative bounded away from zero, restricting to a single
monotonicity interval. The entropy at depth $j$ of this normalized
restriction is $j-o(j)$. Indeed apply the entropy upper bound for
a mixture, adding at most one bit to the average of the conditional
entropies. The number of attainable words of length $q$ in the
observed base $b$ in this part is at least $b^q2^{-o(q)}$.
Each such word pulls back into a bounded number of intervals of
length $O(b^{-q})$. The entropy at depth $\lfloor q\log b\rfloor$
is therefore at most the logarithm of the number of attainable
words plus a bounded error. Thus the preceding Hamming estimate lets us replace
every coordinate by an attainable word, changing test averages by
arbitrarily little. This proves density of the desired visits for
uniform marginals. It needs only full marginal information dimension.

\subsection{A nonuniform marginal and its partners}

Now let the first phase-circle marginal $\lambda$ of the desired
$\gamma\in\mathcal J$ be nonuniform, and let all others be $\mH$.
We explain the extra freedom in choosing $G_m$ at a visit to
$\lambda$ in the first observation, denoted $(b,f)$.
All the other positions are distinct samples even when their
observations agree with the first. They need not satisfy a
nonresonance hypothesis relative to the first.

Fix the desired finite tests and accuracy. In the visit construction
of \cite[Section 8]{PN} the chain of targets starts and ends at
$\mH$ and reaches $\lambda$ in some segment
\[
               [P^{a-1}m,P^am), \qquad q=P^a m.
\]
The integer $P$ can be taken arbitrarily large before the entropy
parameters are chosen. Choose it so that the portion $1/P$ of
earlier positions is negligible at the desired accuracy. We will
also use a small Hamming tolerance $\delta$ in the other coordinates.
Adjoin to the tests on the first coordinate all the marginal tests
needed by the visit. Enlarge $M$ accordingly.

Use again the joint $k$-word law conditional on phase zero modulo
$M$. Its first marginal has entropy at least
\[
             (k-M)h_b(\pi_*\lambda)-\log M .
\]
Indeed its first $k$ digits determine the first $k-M$ digits at
every later residue in one cycle. Averaging the entropy of these
projections and adding $\log M$ bounds the entropy of the unconditional
$(k-M)$-word from above. The other word marginals are uniform.
Approximate the joint word law by a rational law and concatenate
$L_0$ such words, uniformly over all orders with exactly these
joint counts. Take $L_0$ a sufficiently large multiple of the
denominator. In each coordinate the projection is uniform over
the corresponding marginal type class, since any two orders with
the same counts differ by a permutation. The logarithm of the size
of that class is
\[
            L_0\,\Hz(\text{marginal law})+O_k(\log(L_0+1))
\]
by the factorial formula. All joint orders have the desired
averages up to the block errors and the rational approximation.
In particular the first words are legitimate choices in
\cite[Section 3]{PN}, with at least $b^{s_0 R}$ possibilities
for the required $s_0<s_i$ (or $s_0=0$ if $s_i=0$),
where $R=kL_0$. For each partner of base $b'$ the number is at
least $(b')^R2^{-\zeta R}$ for any prescribed $\zeta>0$.
The choices are in order: the finite chain and $P$ first, then
$s_0$, then $k$ large, a sufficiently close rational approximation
and finally $L_0$. Replace $R$ by a common multiple with the
other segments, using independent repetitions. This preserves
the estimates. In the segment displayed above use independent
joint choices of this kind. The first-coordinate marginal construction
is unchanged except for the permissible choice of its word set.

Give the partners independent uniform prefixes prior to this
segment. At length $q$ each partner word has probability at most
$(b')^{-q}2^{\zeta q}$. Thus if a fixed positive fraction of all
words is available to a partner, the probability of Hamming
distance greater than $\delta q$ from those words is exponentially
small in $q$ by taking $\zeta\log_e 2<c_\delta/2$. This argument
uses only the individual partner marginals. No independence between
partners, or between them and the first coordinate, is required.

\subsection{Passing through the smoothing and the cutoffs}

We give the remaining details because having many possible first
words alone would not suffice. At the specified segment retain the
joint choices as auxiliary variables in the sampling description
of \cite[Sections 7--9]{PN}. The uncut density in the original
coordinate is bounded by $W_m(f(x))$, where $W_m$ is one-periodic.
Under $W_m(y)\,dy$ on a unit interval the first $m$ digits before
smoothing are uniform and the succeeding segments use the
independent word choices just described. The smoothing adds, modulo
one, $b^{-m}$ times an independent small-bias digit variable $Z$
and a displacement of size at most $b^{-P^J m}$, where the chain
ends at $P^Jm$. The digits of $Z$ are independent with law
$(1-\theta)\delta_0+\theta\,\mathrm{Unif}\{0,\ldots,b-1\}$.
The subsequent cutoffs only decrease the density.

The displacement has total cost $O(1)$ up to time $q$.
The digit variable has cost $O(1)$ before time $m$, and the sum
of its circle displacements afterwards is bounded by
\[
                 \frac{1}{b-1}\sum_{j=1}^{q-m} Z_j+O_b(1).
\]
This follows by summing the contributions of the digits.
As in the original visit choose $\theta>0$ sufficiently small
for all the tests, including the joint ones. The error after
division by $q$ is as small as required except on an event of
exponentially small probability in $m$. Decreasing the bias
parameter is allowed before the other-observation estimates and
the final derivative cutoffs are fixed in \cite{PN}. The estimates
for the other observations at the \emph{same point} and for
the Fourier transform require only the first marginal sampling
law, so all the bounds used in Section~\ref{sec:visit} still hold.

Take disjoint open subintervals for the requested positions, each
of positive current mass. In the first use a visiting patch whose
core contains a smaller open interval of positive current mass
on which $f$ has derivative bounded away from zero. In each partner
interval restrict similarly to a regular chart. These choices are
possible by atomlessness. By choosing $K$ large the measures with
densities $vP^0_{K,\infty}$ have positive mass on the partner charts.
They are fixed independently of $m$. Thus a fixed positive fraction
of all words at any length is attainable there on sets of positive
mass for these measures: the densities are bounded and each word
pulls back on the chart to length $O((b')^{-q})$. Use these
available words above.

For the first chart the mass of $vG_mP^1_{K,\infty}$ is bounded
below uniformly for large $m$, by \eqref{eq:G}, \eqref{eq:Gdelete}
and the choice of entry tolerance. Changing variables on this
fixed chart costs a bounded factor since the derivative is bounded
away from zero and only finitely many unit translates occur.
Multiplication by $v$ costs another bounded factor.
Thus the total mass lost to the auxiliary failures, including
failure of partner approximation, is exponentially small there.
One can equivalently project the bad samples to the first variable
with their conditional probabilities. A set of first points with
no good auxiliary realization costs at most the mass of the bad
samples. It follows that for every sufficiently large permissible
$m$ there is positive mass of first points admitting the required
partners. Replace each partner string by an available one at
Hamming distance at most $\delta q$. The changed tests still meet
the desired strict tolerance, by the digit estimate. All actual
tails with the selected words work. In particular the event has
positive product mass: there are finitely many tuples of partner
strings at this length, and each selected cylinder has positive
mass in its chart. This works also in the affine mixture
\eqref{eq:visit}, by keeping any one positive term.

\subsection{Preserving the visits}

Schedule the extra visits for countable dense sets of the desired
laws, for all finite lists, finite tests, rational tolerances and
rational disjoint open rectangles, with repetitions. For a nonuniform
first marginal it suffices to choose a countable dense subset within
that part of the compact metrizable space of laws.
Whenever the rectangle has positive current product mass carry
out the visit just proved. Use a patch of the prescribed small
diameter and mass, and choose the next entry and depths accordingly.
The chosen tests can always include those of the current round.

At the infinite exit, inside the open success event choose an open
subrectangle of positive mass and protect the masses of its factors
by the future interval budgets. This request is made before fixing
the finite exit. Thus the event still meets the product of final
supports. Every relatively open product contains a smaller
disjoint rectangle of positive final master product mass by
atomlessness, and a sufficiently late scheduled visit to this
rectangle sees positive current mass. This proves density for
arbitrarily late visits. Continuous tests give open events on
the product of supports. Baire's theorem, closure of cluster sets,
and the already proved separation for distinct points give
Theorem~\ref{th:typical}(ii).
\par\bigskip
\phantomsection\addcontentsline{toc}{section}{References}
\small
\paragraph{Proof materials.}
The \href{https://github.com/AxelHu/lean-formalizations/tree/0751018859257e4b255d335645af2c2d30dceced/power-dimensions}{Lean proofs and reproduction guide} cover repeated sampling inequalities
and the finite allocation for supports. The same repository gives
exact rational checks for the seventh-order example. Realization,
Fourier decay and the orbit statements are proved on paper.

\end{document}